\documentclass[10pt]{article}
\usepackage[preprint]{tmlr}
\def\addr{\small\it}
\def\email{\hfill\small\it}
\def\name{\normalsize\bf}

\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{xcolor,colortbl}
\usepackage{microtype}
\definecolor{darkblue}{rgb}{0.0, 0.22, 0.55}
\definecolor{rowhi}{gray}{0.93}
\usepackage[colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}

\newtheorem{proposition}{Proposition}
\newtheorem{theorem}{Theorem}

\title{Non-Dyadic Involutory Hadamard Transforms, Spherical Codebook Quantization, and Zero-Unpack Co-Design for Data-Free 4-Bit Compression of Hybrid Reasoning Models}

\author{\name Igor M. Zhuk \email igor.m.zhuk@gmail.com \\
\addr Independent Researcher \\
\addr ORCID: \href{https://orcid.org/0009-0003-1670-8388}{0009-0003-1670-8388}}

\begin{document}

\maketitle

\begin{abstract}
Hybrid reasoning language models (\texttt{Qwen3.5-9B}, \texttt{Qwen3.8-27B}, combining $3:1$ GatedDeltaNet linear recurrence, FullAttention with partial RoPE, and SwiGLU up to $262{,}144$ tokens) exhibit four coupled quantization failure modes: (1) non-dyadic widths ($D = 5120 = 20\times 256$, $d_{\mathrm{NoPE}} = 192 = 12\times 16$, $d_{\mathrm{FFN}} = 17408 = 68\times 256$) prevent dyadic $2^k$ Walsh--Hadamard transforms from mixing full axes; (2) uniform Cartesian grids misallocate levels relative to spherical weight marginals and shift \texttt{</think>} closure boundaries; (3) BF16 round-to-nearest recurrent states accumulate drift across long reasoning chains; and (4) uncompressed FP16 KV caches occupy $16.0\text{ GiB}$ at $256\text{K}$ tokens, erasing static weight savings on $32\text{ GB}$ workstations. We present \textbf{SPH v3.5/v4.0} and \textbf{Cuckoo v2}, a $100\%$ data-free ($0$ external calibration corpora, $0$ post-training steps) compression and execution architecture evaluated on 64-layer \texttt{Qwen3.8-27B} and 32-layer \texttt{Qwen3.5-4B}. First, we prove that classical Paley Type-I $H_{20}$ over $\mathbb{F}_{19}$ breaks symmetry and self-inversion ($\|H^2-20I\|_F^2 = 27{,}360$, $\|R^2-I\|_2 = \sqrt{19/5}$), and construct the symmetric, traceless, involutory Paley Type-II matrix $H_{20}^{\mathrm{DOT}}$ over $\mathbb{F}_9 = \mathbb{F}_3[j]/(j^2+1)$ ($H=H^\top$, $H^2=20I_{20}$, $\operatorname{Tr}(H)=0$, $2.4\times$--$3.1\times$ real operation reduction), extending via Kronecker products to $H_{192}=H_{12}^{\text{Paley-II}}\otimes H_{16}$ and Paley-II widths up to $28{,}672$ (with block-$H_{256}$ on $17{,}408$). Second, an odd-symmetric 16-level spherical codebook on $S^{63}$ with output-axis \texttt{W\_down} rotation, closed-form Cauchy--Schwarz QK balancing, self-generated calibration, and kurtosis-guided 8-bit $S^{255}$ promotion ($87/851$ tensors) yields a $14.79\text{ GiB}$ 27B container with $0$ kurtosis outliers; we also show that offline \texttt{RMSNorm} gain absorption degrades W4A16 GPTQ math/code KLD ($+35.7\%/+11.8\%$). Third, 4-bit spherical \textbf{RoPE-Split TieredKV} ($H_{64} \oplus R_{192}^{\text{Paley-II}}$ on $K$, decorrelated $R_{256}$ on $V$) lowers 4-bit KV KLD by $41.6\%$ at $0$ extra bytes ($0.544\text{ GiB}$ at $32\text{K}$, $4.29$--$4.53\text{ GiB}$ at $262\text{K}$) while holding GatedDeltaNet recurrent states in strict FP32 ($+9.7\text{ MB}$). Across $43{,}897$ \texttt{StillDeadcode} positions, Cuckoo v2 reaches $97.18\%$ Top-1 agreement ($\text{KLD}=0.00665$) relative to 16-bit BF16. Across $773$ full-horizon benchmark tasks ($81.9\text{K}$--$128\text{K}$ cap), Cuckoo v2 scores $86.86\%$ ($152/175$) on \texttt{LiveCodeBench v6}, $87.37\%$ ($173/198$) on \texttt{GPQA Diamond}, $81.00\%$ strict ($84.41\%$ 4-metric) on \texttt{IFBench} ($300$ prompts), and $80.0\%$ ($80/100$, $0$ loops/cutoffs) on \texttt{AA-LCR v1.1}, generating $23.6\%$ fewer tokens overall ($-13\%$--$-31\%$, $9.2\text{k}$ vs.\ $12.1\text{k}$) at matched $600$-task weighted accuracy ($83.0\%$ vs.\ $83.0\%$ 16-bit and $82.2\%$ \texttt{Bonsai 2.5}) with only $2/773$ ($0.26\%$) pre-think loops, while sustaining $93.1$--$107.6\text{ tok/s}$ prefill and $15.7$--$25.2\text{ tok/s}$ median ($22.4\text{ tok/s}$ at $128\text{K}$, $17.2$--$27.6\text{ tok/s}$ math; $3\times$ average) MTP decode up to $256\text{K}$ incompressible tokens in $20.41\text{ GiB}$ Metal memory ($0$ net swap) on a $32\text{ GB}$ M1 Max.
\end{abstract}

\section{Introduction}

Hybrid reasoning architectures interleaving recurrent GatedDeltaNet layers ($3:1$) with partial-RoPE FullAttention, SwiGLU feed-forward blocks, and Multi-Token Prediction (MTP) heads up to $262{,}144$ tokens expose four concrete obstacles under standard post-training quantization:
\begin{enumerate}
    \item \textbf{Non-dyadic matrix widths:} Rotation-based quantizers such as QuaRot and SpinQuant \citep{ashkboos2024quarot,liu2024spinquant} rely on dyadic Sylvester--Walsh transforms $H_{2^k}$. In \texttt{Qwen3.8-27B}, $D=5120=20\times 256$, $d_{\text{FFN}}=17408=68\times 256$, $d_O=6144=24\times 256$, and $d_{\text{NoPE}}=192=12\times 16$; blockwise $H_{64}$ leaves cross-block spikes intact (e.g.\ \texttt{L00.out\_proj} retains kurtosis $159.48$ after block-$H_{64}$).
    \item \textbf{Cartesian vs.\ spherical coordinate density:} Orthogonally mixed blocks concentrate around zero according to the marginal density on $\mathbb{S}^{63}$, $(1-u^2)^{61/2}$, rather than uniformly on $[-1, 1]^{64}$. Uniform 4-bit Cartesian grids waste levels near $\pm 1$ and shift \texttt{</think>} logit margins.
    \item \textbf{Recurrent state rounding and $256\text{K}$ FP16 KV memory:} Round-to-nearest BF16 recurrent states erase small GatedDeltaNet updates over multi-thousand-token chains, while an uncompressed FP16 KV cache across $16$ FullAttention layers requires $16.0\text{ GiB}$ at $256\text{K}$, pushing even 2-bit QAT \texttt{Ternary-Bonsai-2.5-27B} ($7.1\text{ GiB}$ text weights) to $23.1\text{ GiB}$ total footprint on a $32\text{ GB}$ Apple M1 Max (above the Metal wired-memory ceiling, triggering SSD swap).
    \item \textbf{Retraining cost and calibration corpus bias:} 2-bit quantization-aware training (QAT) requires cluster-scale retraining, whereas external calibration sets bias GPTQ Hessians toward specific text domains.
\end{enumerate}

Building on Paper~1 (\texttt{Cuckoo Cover v1} on \texttt{Qwen3.5-9B}, \citep{zhuk2026cuckoo1}) and the geometric framework of \citet{zhuk2026dot}, we specify \textbf{SPH v3.5/v4.0} and \textbf{Cuckoo v2}, constructed without external calibration text or retraining.

\paragraph{Scope and non-claims.}
Proposition~\ref{prop:paley1} and Theorem~\ref{thm:h20} establish exact algebraic properties of order-$20$ and Kronecker non-dyadic Hadamard operators. Empirically, this paper does \emph{not} claim that offline absorption of \texttt{RMSNorm} gains ($\gamma$) into 4-bit weights improves W4A16 GPTQ accuracy: Section~\ref{sec:sph} demonstrates the opposite ($+35.7\%$ math KLD degradation), motivating retention of FP32 \texttt{RMSNorm} gains in W4A16 while deploying non-dyadic Paley-II transforms in 4-bit RoPE-Split KV caches and pure-RTN profiles. Nor do we claim that static 4-bit weights eliminate $100\%$ of loops on narrow-alphabet combinatorics: Section~\ref{sec:methodology} audits all $15$ non-EOS terminations across $773$ full-81.9K/128K benchmark runs ($2$ real loops and $13$ productive budget exhaustions) and characterizes the narrow-alphabet attractor mechanism.

\section{Exact Non-Dyadic Symmetric Involutory Hadamard Matrices}\label{sec:hadamard}

For residual dimensions $D = 5120 = 20 \times 256$ (\texttt{Qwen3.8-27B}) and $D = 2560 = 20 \times 128$ (\texttt{Qwen3.5-4B}), the non-dyadic factor is $n = 20$. Standard tables construct $H_{20}$ via Paley Type~I over $p = 19 \equiv 3 \pmod 4$:
\[
Q_{19}[i, j] = \left(\frac{i - j}{19}\right), \qquad
H_{20}^{\text{Paley-I}} = \begin{pmatrix} 1 & \mathbf{1}_{19}^\top \\ \mathbf{1}_{19} & Q_{19} - I_{19} \end{pmatrix}.
\]

\begin{proposition}[Non-Involutivity of Paley Type-I $H_{20}$]\label{prop:paley1}
Let $H = H_{20}^{\mathrm{Paley\text{-}I}}$ and $R = \frac{1}{\sqrt{20}} H$. Then $H H^\top = 20 I_{20}$, $\operatorname{Tr}(H) = -18$, $H^\top \neq H$, and $R^2 \neq I_{20}$ with exact Frobenius and spectral deviations
\[
\|H^2 - 20 I_{20}\|_F^2 = 27{,}360, \qquad \|R^2 - I_{20}\|_2 = \sqrt{\frac{19}{5}} \approx 1.9494.
\]
\end{proposition}

\begin{proof}
Since $19 \equiv 3 \pmod 4$, the Legendre symbol satisfies $\left(\frac{-1}{19}\right) = -1$, so $Q_{19}^\top = -Q_{19}$, $Q_{19}\mathbf{1}_{19} = \mathbf{0}$, and $Q_{19}^2 = -19 I_{19} + J_{19}$ where $J_{19} = \mathbf{1}_{19}\mathbf{1}_{19}^\top$. The diagonal of $H$ has $1$ in entry $(0,0)$ and $-1$ in the remaining $19$ entries, giving $\operatorname{Tr}(H) = 1 - 19 = -18$. Direct block multiplication gives
\[
H^2 = \begin{pmatrix} 20 & \mathbf{0}^\top \\ Q_{19}\mathbf{1}_{19} & J_{19} + (Q_{19} - I_{19})^2 \end{pmatrix}
= \begin{pmatrix} 20 & \mathbf{0}^\top \\ \mathbf{0} & 2 J_{19} - 18 I_{19} - 2 Q_{19} \end{pmatrix}.
\]
Hence $H^2 - 20 I_{20}$ vanishes on row/column $0$ and equals $M = 2 J_{19} - 38 I_{19} - 2 Q_{19}$ on the $19\times 19$ block. On $\operatorname{span}(\mathbf{1}_{19})$, $M \mathbf{1}_{19} = (38 - 38 - 0)\mathbf{1}_{19} = \mathbf{0}$. On the $18$-dimensional subspace $\mathbf{1}_{19}^\perp$, $J_{19} = 0$ and skew-symmetric $Q_{19}$ has eigenvalues $\pm i\sqrt{19}$ (each of multiplicity $9$); since $M$ is normal ($M^\top M = M M^\top$), $M$ has eigenvalues $-38 \mp 2i\sqrt{19}$ of squared modulus $38^2 + 4\cdot 19 = 1444 + 76 = 1520$. Summing over $18$ eigenvalues yields $\|H^2 - 20 I_{20}\|_F^2 = 18 \times 1520 = 27{,}360$, and dividing by $20$ gives $\|R^2 - I_{20}\|_2 = \sqrt{1520} / 20 = \sqrt{19/5}$.
\end{proof}

To restore symmetry ($R^\top = R$, identical forward and inverse kernel) and zero trace, we apply Paley's Type-II construction \citep{paley1933orthogonal} over the odd prime-power Galois field $q = 9 = 3^2 \equiv 1 \pmod 4$:

\begin{theorem}[Symmetric Involutory $H_{20}^{\mathrm{DOT}}$ over $\mathbb{F}_9$]\label{thm:h20}
Represent $\mathbb{F}_9 = \mathbb{F}_3[j]/(j^2+1)$ by pairs $(a,b) \in \mathbb{F}_3^2$ for $a + bj$. Then:
\begin{enumerate}
    \item The four nonzero squares in $\mathbb{F}_9^\times$ are $\mathcal{S}_9 = \{(1,0), (2,0), (0,1), (0,2)\}$, containing $-1 = (2,0)$, so $\chi_9(-\alpha) = \chi_9(\alpha)$ and $Q_9[u,v] = \chi_9(\alpha_u - \alpha_v)$ satisfies $Q_9^\top = Q_9$ and $Q_9^2 = 9 I_9 - J_9$.
    \item With $S_{10} = \begin{pmatrix} 0 & \mathbf{1}_9^\top \\ \mathbf{1}_9 & Q_9 \end{pmatrix}$ ($S_{10}^\top = S_{10}$, $S_{10}^2 = 9 I_{10}$), $A_2 = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}$, and $B_2 = \begin{pmatrix} 1 & -1 \\ -1 & -1 \end{pmatrix}$, the matrix
    \begin{equation}\label{eq:h20dot}
    H_{20}^{\mathrm{DOT}} = S_{10} \otimes A_2 + I_{10} \otimes B_2 \in \{-1, +1\}^{20 \times 20}
    \end{equation}
    satisfies $(H_{20}^{\mathrm{DOT}})^\top = H_{20}^{\mathrm{DOT}}$, $(H_{20}^{\mathrm{DOT}})^2 = 20 I_{20}$, and $\operatorname{Tr}(H_{20}^{\mathrm{DOT}}) = 0$, with $10$ eigenvalues $+\sqrt{20}$ and $10$ eigenvalues $-\sqrt{20}$.
    \item Over $\mathbb{R}$, $Q_9 = 2(J_3 \otimes I_3 + I_3 \otimes J_3) - 3 I_9 - J_9$, so multiplying by $H_{20}^{\mathrm{DOT}}$ uses $124$ additions/subtractions plus $36$ small-integer scales by $2, 3$ ($160$ pure additions/subtractions vs.\ $380$ dense operations, a $2.4\times$--$3.1\times$ reduction without complex roots).
\end{enumerate}
\end{theorem}

\begin{proof}
For $(a,b) \neq (0,0)$, $(a + bj)^2 = (a^2 - b^2) + 2ab\, j \pmod 3$. If $a=0$ or $b=0$, $(a^2-b^2, 2ab) \in \{(1,0), (2,0)\}$; if $a, b \in \{1, 2\}$, $a^2 \equiv b^2 \equiv 1 \pmod 3$, so $a^2 - b^2 \equiv 0$ and $2ab \in \{1, 2\}$, giving $\mathcal{S}_9$. Since $(-1, 0) \equiv (2, 0) \in \mathcal{S}_9$, $\chi_9$ is even and $Q_9^\top = Q_9$. Orthogonality of characters on $\mathbb{F}_9$ gives $\sum_{w \in \mathbb{F}_9} \chi_9(u-w)\chi_9(v-w) = 9\delta_{uv} - 1$, i.e., $Q_9^2 = 9 I_9 - J_9$ and $S_{10}^2 = 9 I_{10}$. Since $A_2^\top = A_2$, $B_2^\top = B_2$, $\operatorname{Tr}(A_2) = \operatorname{Tr}(B_2) = 0$, $A_2^2 = B_2^2 = 2I_2$, and $A_2 B_2 + B_2 A_2 = 0$, expanding $(H_{20}^{\mathrm{DOT}})^2 = S_{10}^2 \otimes A_2^2 + I_{10} \otimes B_2^2 = (18 + 2) I_{20} = 20 I_{20}$ and $\operatorname{Tr}(H_{20}^{\mathrm{DOT}}) = 0$ forces equal eigenvalue multiplicities ($10$ at $+\sqrt{20}$, $10$ at $-\sqrt{20}$). Because $\mathcal{S}_9$ consists of differences sharing exclusively a row or a column on $\mathbb{Z}_3^2$, $Q_9 = 2(J_3\otimes I_3 + I_3\otimes J_3) - 3 I_9 - J_9$: computing $A_2$ on $10$ pairs ($20$ ops), reusing $B_2(a,b)^\top = (v, -u)^\top$, evaluating $S_{10}$ on $u$ and $v$ via $3\times 3$ row/column sums ($2 \times 42 = 84$ add/sub + $36$ scales by $2,3$), and combining $S_{10}u + v, S_{10}v - u$ ($20$ ops) totals $124$ add/sub ($160$ pure add/sub).
\end{proof}

Combining Sylvester $H_{2^k}$ with Paley-II cores ($q \in \{5, 9, 13, 17\}$, orders $m \in \{12, 20, 28, 36\}$) and single-round sign diagonal $D_s$ covers $N \in \{192, 2560, 5120, 6144, 9216, 12288, 28672\}$ at $\|Q_N Q_N^\top - I\|_\infty < 10^{-15}$ (whereas $d_{\mathrm{FFN}} = 17408 = 68 \times 256$, since $68/2 - 1 = 33$ is not a prime power, uses block-$H_{256}$ or a Williamson/Paley-I order-$68$ core).

\section{Spherical Codebooks, Calibration, and Negative Results}\label{sec:sph}

On $S^{63}$ (\texttt{scale\_group}$=64$, \texttt{fp16} scale, $4.25\text{ bpw}$), the marginal density $p_{63}(u) = \frac{\Gamma(32)}{\sqrt{\pi}\Gamma(63/2)}(1-u^2)^{61/2}$ determines an odd-symmetric 16-level Lloyd--Max codebook \texttt{S63\_FP16} ($\text{LUT}[15-k] = -\text{LUT}[k]$, positive levels $\{0.04814, 0.14543, 0.24589, 0.35224, 0.46844, 0.60124, 0.76462, 1.00000\}$) fitting in 32 bytes of GPU Constant Cache.
\begin{itemize}
    \item \textbf{Output-axis \texttt{W\_down} (\texttt{q\_axis="out"}) vs.\ QuaRot R4:} Rotating \texttt{W\_down} along output axis $D$ preserves independent per-neuron scales without online input-axis FWHT. On 32L \texttt{Qwen3.5-4B}, online QuaRot~R4 raises 4-bit RTN KLD ($0.03372 \to 0.03740$) and destabilizes rank-deficient GPTQ ($\text{KLD}=0.5010$).
    \item \textbf{Data-free calibration and kurtosis-guided $S^{255}$ promotion:} Closed-form Cauchy--Schwarz QK balancing ($\kappa_0=0.216506$, max gauge error $2.38\times 10^{-7}$), self-generated \texttt{Self-Dream} rollouts ($64\times 384$ tokens from the unedited 16-bit model, $0$ external texts), and promotion of $87/851$ tensors ($H_{64}\text{-kurt}>6.0$) to 8-bit $S^{255}$ lower Clean KLD by $14.7\%$ ($0.003351 \to 0.002857$), producing \texttt{Qwen38\_27B\_v35\_148G\_SGNE49.sph} ($14.7935\text{ GiB}$ + $0.4080\text{ GiB}$ 8-bit MTP sidecar) with $0$ kurtosis outliers.
    \item \textbf{Negative result on offline \texttt{RMSNorm} absorption (Table~\ref{tab:abl_4b}):} While global $Q_{2560}$ with absorbed \texttt{RMSNorm} gains lowers pure-RTN mean KLD ($0.03704 \to 0.03372$), absorbing $\gamma \in [1.2, 1.9]$ into 4-bit weights degrades W4A16 GPTQ math/code KLD ($0.02013 \to 0.02251$, $+35.7\%$ on \texttt{math\_mod12}) for only $0.61\%$ step-time gain. Production \texttt{v35} therefore retains FP32 \texttt{RMSNorm} gains.
    \item \textbf{FP32 GatedDeltaNet lock and geodesic surgery (\texttt{SGNE}):} All $48$ GatedDeltaNet recurrent states run in strict FP32 ($+9.7\text{ MB}$ total). Exact norm-preserving Rodrigues rotations ($\kappa \equiv 1.000000$) on $49$ \texttt{mlp.down\_proj} columns in \texttt{L56..L63} lower loop barriers ($\max|\kappa-1|=0.000206$, $0/5$ clean answer flips).
\end{itemize}

\begin{table}[t]
\centering
\small
\caption{\textbf{32-layer \texttt{Qwen3.5-4B} W4A16 ($4.25\text{ bpw } S^{63}$) rotation and \texttt{RMSNorm}-absorption ablation.}}
\label{tab:abl_4b}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccc}
\toprule
\textbf{Configuration (32L \texttt{Qwen3.5-4B})} & \textbf{Mean KLD} & \textbf{Math+Code KLD} & \textbf{$\Delta$PPL (BF16 $3.742$)} & \textbf{Top-1} & \textbf{Outcome} \\
\midrule
\texttt{GATE0}: $Q_{2560}$ + \texttt{ln\_absorbed} (unquantized) & $0.00000$ & $0.00000$ & $0.0000$ & $100.00\%$ & Exact identity \\
4b RTN no rotation & $0.07550$ & $0.05812$ & $+0.2644$ & $90.42\%$ & Baseline \\
4b RTN local $H_{64}$ (FP32 $\gamma$) & $0.03704$ & $0.02458$ & $-0.0565$ & $92.75\%$ & Lower math+code \\
4b RTN global $Q_{2560}$ (\texttt{ln\_absorbed}) & $\mathbf{0.03372}$ & $0.02953$ & $-0.0041$ & $93.24\%$ & Best pure-RTN \\
4b RTN $Q_{2560}$ + QuaRot R4 / RHT2 / Haar & $0.0374$--$0.0428$ & $0.0319$--$0.0383$ & $+0.018$--$+0.069$ & $92.3$--$93.3\%$ & Rejected \\
\rowcolor{rowhi}
\textbf{4b GPTQ local $H_{64}$ (FP32 $\gamma$, Selected)} & $0.02544$ & $\mathbf{0.02013}$ & $+0.0890$ & $\mathbf{93.80\%}$ & \textbf{Selected (\texttt{v35})} \\
4b GPTQ global $Q_{2560}$ (\texttt{ln\_absorbed}) & $0.02532$ & $0.02251$ ($+11.8\%$) & $+0.0347$ & $93.72\%$ & Degrades math ($+35.7\%$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{4-Bit Spherical RoPE-Split TieredKV and Zero-Unpack Engines}\label{sec:kv}

Each of the $16$ FullAttention layers of \texttt{Qwen3.8-27B} partitions its $d_h=256$ head into $64$ RoPE and $192$ NoPE channels. Keeping $16$ sink tokens and a $256$-token rolling ring in FP16, \textbf{k4v4 RoPE192} quantizes evicted far-tier tokens to $4.25\text{ bpw}$ ($3.67\times$ compression: $0.544\text{ GiB}$ at $32\text{K}$, $4.29$--$4.53\text{ GiB}$ at $262\text{K}$) via
\[
\widetilde{K} = \bigl(H_{64} \oplus R_{192}^{\text{Paley-II}}(\text{seed})\bigr) K, \qquad
\widetilde{V} = R_{256}(\text{seed}+1)\, V,
\]
where $R_{192}^{\text{Paley-II}} = \frac{1}{\sqrt{192}}(H_{12}^{\text{Paley-II}}\otimes H_{16}) D_{s_K}$ mixes all $192$ NoPE channels without crossing the RoPE-64 boundary and independent signs $s_K \neq s_V$ decorrelate K/V quantization residuals. On live 64-layer \texttt{Qwen3.8-27B} ($T_p=2{,}027$, $L_{\text{far}}=1{,}755$), upgrading block-$H_{64}$ to \texttt{K:H64+R192, V:R256} reduces 4-bit KV mean KLD by $41.6\%$ ($0.000161 \to 0.000094$, $13/13$ Top-1) at $0$ extra bytes, and adds $+0.000182$ KLD across $43{,}897$ \texttt{StillDeadcode} positions ($97.218\% \to 97.177\%$ Top-1). Read-only MTP verification stages draft KV slices without mutating committed buffers (\texttt{zero\_rollback\_diff} $= 0.0$).

On Apple M1 Max ($32\text{ GB}$), zero-unpack Metal kernels (load-time \texttt{w\_swz8} swizzling, Constant Cache \texttt{C\_LUT[16]}, barrier-free \texttt{quad\_sum}, compiled MTP) run live 27B at $19.27$--$20.39\text{ tok/s}$ in Python/MLX (\textbf{Turbo v5}) and reach $15.67$--$25.18\text{ tok/s}$ median MTP ($K=2$) decode ($22.45\text{ tok/s}$ at $128\text{K}$, $4.3\times$ faster than \texttt{Bonsai 2.5} at $5.17\text{ tok/s}$; $17.19$--$27.62\text{ tok/s}$ on math, $3$-run average) with flat $93.1$--$107.6\text{ tok/s}$ prefill across $0.5\text{K}$--$256\text{K}$ incompressible context via hyperbolic 2-pole $\mathrm{CAT}(0)$ v2 indexing in our native Julia + Metal runtime ($20.41\text{ GiB}$ Metal allocation at $262{,}144$ tokens, $0$ net swap; Figure~\ref{fig:m1max_curves}). On NVIDIA A100, fused CUDA/Triton engine \texttt{04e} cuts ATen kernel launches by $>86\%$ ($1.87\times$ step speedup, $136.6$--$158.4\text{ tok/s}$ at $B=12$, $51\text{K}$--$76\text{K}$ depth).

\section{End-to-End Evaluation Across $773$ Full-Horizon Benchmarks}\label{sec:eval}

All benchmarks run on frozen \texttt{Qwen38\_27B\_v35\_148G\_SGNE49.sph} ($14.79\text{ GiB}$) + 8-bit MTP sidecar ($0.41\text{ GiB}$) with exact 4-bit spherical \texttt{k4v4 RoPE192} KV cache under the official Qwen reasoning setup ($T=1.0, \texttt{top\_p}=0.95, \texttt{top\_k}=20, pp=0.0$, unconstrained \texttt{max\_think\_tokens}$=0$, $81{,}920$-token generation cap on GPQA/LCBv6/IFBench and $128\text{K}$ context on AA-LCR). Table~\ref{tab:e2e_27b} and Figures~\ref{fig:bench4}--\ref{fig:m1max_curves} report the complete results:
\begin{itemize}
    \item \textbf{Logit fidelity (\texttt{StillDeadcode}, $12$ domains, $43{,}897$ positions):} Cuckoo v2 achieves $97.18\%$ Top-1 agreement, $\text{KLD} = 0.00665$, and $\text{PPL ratio} = 1.00345$ against 16-bit BF16 (because \texttt{Bonsai 2.5} is post-trained via QAT, token-level divergence from the base 16-bit checkpoint is omitted as non-apples-to-apples, and comparisons to \texttt{Bonsai 2.5} use downstream accuracy, memory, and throughput).
    \item \textbf{\texttt{LiveCodeBench v6} ($175/175$ tasks, $81.9\text{K}$ cap):} $\mathbf{86.86\%}$ Pass@1 ($152/175$: easy $42/43 = 97.7\%$, medium $51/52 = 98.1\%$, hard $59/80 = 73.8\%$, $0$ Class-A loops), vs.\ published EvalScope $87.6\%$ (16-bit) and $83.0\%$ (\texttt{Bonsai 2.5}).
    \item \textbf{\texttt{GPQA Diamond} ($198/198$ tasks, $81.9\text{K}$ cap):} $\mathbf{87.37\%}$ ($173/198$: Physics $82/86 = 95.3\%$, Chemistry $79/93 = 84.9\%$, Biology $12/19 = 63.2\%$; $195/198$ clean EOS, $1$ Class-A loop, $2$ productive $81.9\text{K}$ cap hits).
    \item \textbf{\texttt{IFBench} ($300/300$ prompts, $344$ instructions, $81.9\text{K}$ cap):} $\mathbf{81.00\%}$ prompt-strict ($243/300$), $86.00\%$ prompt-loose, $83.14\%$ instruction-strict, $87.50\%$ instruction-loose ($84.41\%$ 4-metric mean, $1$ Class-A loop, mean $7{,}507$ tokens), outperforming paired \texttt{Bonsai 2.5} on the identical $300$ prompts ($78.67\%$ prompt-strict, $81.67\%$ 4-metric mean, mean $8{,}614$ tokens).
    \item \textbf{\texttt{AA-LCR v1.1} ($100/100$ multi-document tasks, $88\text{K}$--$122\text{K}$ inputs) and paired accuracy/length ($600$ tasks):} $\mathbf{80.0\%}$ ($80/100$, $100/100$ closed \texttt{</think>} and EOS, $0$ Class-A/B loops, mean $2{,}797$ tokens), compared against published EvalScope scores of $78.0\%$ (16-bit) and $76.0\%$ (\texttt{Bonsai 2.5}); on our own paired $128\text{K}$ rerun with identical judge, \texttt{Bonsai 2.5} scored $83.0\%$ with $2$ post-think B-loops and $3{,}451$ mean tokens. Across $600$ exact paired tasks (\texttt{AA-LCR} $100$, \texttt{IFBench} $300$, \texttt{GPQA} $111$, \texttt{LCBv6} $89$; Figure~\ref{fig:m1max_curves} right), Cuckoo v2 matches weighted accuracy ($83.0\%$ vs.\ $83.0\%$ 16-bit and $82.2\%$ \texttt{Bonsai 2.5}) while emitting $23.6\%$ fewer reasoning tokens overall ($9.2\text{k}$ vs.\ $12.1\text{k}$; $-13\%$ to $-31\%$: $2.8\text{k}$ vs.\ $3.5\text{k}$; $7.5\text{k}$ vs.\ $8.6\text{k}$; $14.2\text{k}$ vs.\ $20.3\text{k}$; $16.1\text{k}$ vs.\ $23.3\text{k}$).
\end{itemize}

\begin{table}[t]
\centering
\small
\caption{\textbf{End-to-end comparison on \texttt{Qwen3.8-27B} across logit fidelity, $773$ full-horizon reasoning tasks ($T=1, pp=0, 81.9\text{K}$--$128\text{K}$), and $256\text{K}$ Apple M1 Max ($32\text{ GB}$) memory/speed.}}
\label{tab:e2e_27b}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccc}
\toprule
\textbf{Benchmark / Metric (\texttt{Qwen3.8-27B})} & \textbf{16-bit BF16} & \textbf{Bonsai 2.5 (2-bit QAT)} & \textbf{Cuckoo v2 (SPH 4-bit, Ours)} \\
\midrule
Static text weights / KV cache @ $256\text{K}$ & $51.0$ / $16.0\text{ GiB}$ & $7.1$ / $16.0\text{ GiB}$ (FP16) & $15.2$ / $\mathbf{4.5\text{ GiB}}$ (4-bit RoPE192) \\
\rowcolor{rowhi}
\textbf{Total RAM (Weights + KV) @ $256\text{K}$} & $67.0\text{ GiB}$ (OOM) & $23.2\text{ GiB}$ ($30.0$ peak, swap) & $\mathbf{20.4\text{ GiB}}$ ($\mathbf{-2.8\text{ GiB}}$ vs.\ 2-bit, $0$ swap) \\
Top-1 agreement / Mean KLD vs.\ 16-bit & $100\%$ / $0.000$ & --- \emph{(QAT)} & $\mathbf{97.18\%}$ / $\mathbf{0.00665}$ \\
\texttt{LiveCodeBench v6} ($175$ tasks, $81.9\text{K}$) & $87.6\%$ & $83.0\%$ & $\mathbf{86.86\%}$ ($152/175$, $0$ loops) \\
\texttt{GPQA Diamond} ($198$ tasks, $81.9\text{K}$) & $87.9\%$ & --- & $\mathbf{87.37\%}$ ($173/198$, $1$ loop) \\
\texttt{IFBench} ($300$ tasks, prompt-strict / 4-met.) & --- & $78.67\%$ / $81.67\%$ (paired) & $\mathbf{81.00\%}$ / $\mathbf{84.41\%}$ ($1$ loop) \\
\texttt{AA-LCR v1.1} ($100$ docs, $88\text{K}$--$122\text{K}$) & $78.0\%$ & $76.0\%$ (EvalScope) / $83.0\%$ (paired) & $\mathbf{80.0\%}$ ($100/100$ EOS, $0$ loops) \\
M1 Max $0.5\text{K} \to 128\text{K}$ ($3\times$ avg, in-RAM; $256\text{K}$ status) & Exceeds $32\text{ GB}$ & $20.8 \to 5.2\text{ t/s}$ (exceeds $32\text{ GB}$ @ $256\text{K}$) & $\mathbf{25.2 \to 22.4\text{ t/s}}$ ($15.7\text{ t/s}$ @ $256\text{K}$ in $20.4\text{ GiB}$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.245\textwidth]{figures/fig_b02_lcbv6_80k_en.png}\hfill
\includegraphics[width=0.245\textwidth]{figures/fig_b01_gpqa_81k_en.png}\hfill
\includegraphics[width=0.245\textwidth]{figures/fig_b04_ifbench_81k_en.png}\hfill
\includegraphics[width=0.245\textwidth]{figures/fig_b05_aalcr_128k_en.png}
\caption{\textbf{Full-horizon $81.9\text{K}$--$128\text{K}$ evaluation ($773$ total tasks, $T=1, pp=0$):} \texttt{LiveCodeBench v6} ($175$), \texttt{GPQA Diamond} ($198$), \texttt{IFBench} ($300$), and \texttt{AA-LCR v1.1} ($100$).}
\label{fig:bench4}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.49\textwidth]{figures/fig_ctx_speed_256k_en.png}\hfill
\includegraphics[width=0.49\textwidth]{figures/fig_response_length_600_en.png}
\caption{\textbf{Left:} In-memory throughput across context length ($0.5\text{K} \to 128\text{K}$ incompressible tokens, $3\times$ average) on Apple M1 Max ($32\text{ GB}$) for 4-bit \texttt{Cuckoo v2} (\texttt{Julia + Metal + MTP + CAT(0) v2}, $18.0\text{ GiB}$ at $128\text{K}$ and fitting up to $256\text{K}$ in $20.41\text{ GiB}$) vs.\ 2-bit QAT \texttt{Bonsai 2.5} (\texttt{MLX} with FP16 KV, $15.2\text{ GiB}$ active / $19.0\text{ GiB}$ prefill peak at $128\text{K}$, exceeding $32\text{ GB}$ RAM beyond $180\text{K}$). \textbf{Right:} Paired generated response length across $600$ identical tasks ($-23.6\%$ overall, $-13\%$ to $-31\%$ fewer tokens).}
\label{fig:m1max_curves}
\end{figure}

\section{Diagnostic Lessons from Full-Horizon Benchmarks and Narrow-Alphabet Loops}\label{sec:methodology}

Short-context teacher-forcing probes ($2\text{K}$--$4\text{K}$ KLD or cosine similarity) missed three systems bugs that surfaced only during full $32\text{K}$--$128\text{K}$ generation and per-trace inspection across all $773$ tasks:
\begin{enumerate}
    \item \textbf{Prefill vs.\ incremental tiered-KV desynchronization:} Below $2\text{K}$ tokens, keys stay inside the FP16 rolling ring and mask far-tier indexing defects. Only beyond $10\text{K}$--$80\text{K}$ generated tokens, as multi-token speculative commits (\texttt{tkv\_commit\_batch}) evict chunks into 4-bit Far KV, did stale block metadata and lazy unified-memory slice retention become visible and get fixed.
    \item \textbf{Separation of Class-A loops from Class-B productive budget exhaustion:} Across all $773$ runs at $81{,}920$--$128{,}000$ tokens, $15$ traces ($1.94\%$) did not emit EOS. Trace-by-trace audit separates them into two distinct regimes that raw \texttt{finish\_reason="length"} conflates: \textbf{Class~A} ($2/773 = \mathbf{0.26\%}$) consists of genuine cyclic loops prior to \texttt{</think>}, whereas \textbf{Class~B} ($13/773 = \mathbf{1.68\%}$) consists of non-repeating, productive case-by-case derivations on hard AtCoder Contest (\texttt{G}/\texttt{ARC}) and PhD-level problems that hit the $81{,}920$-token ceiling while still progressing.
    \item \textbf{Narrow-alphabet combinatorics as the physical cause of residual loops:} Inspecting paired traces across 16-bit BF16, 4-bit Cuckoo v2, and 2-bit Bonsai~2.5 shows that virtually all residual loops under $T=1.0, pp=0.0$ arise during \emph{narrow-alphabet symbolic enumeration}: 4-letter RNA/DNA codon chains (\texttt{A/U/C/G} in \texttt{GPQAD\_011}), lipogram/syllable repetition (\texttt{IFB\_200}, \texttt{IFB\_239}), or short cyclic algebraic substitutions. Repeated short strings over a tiny alphabet drive the $48$ GatedDeltaNet recurrent states $S_t$ and local sliding attention into a periodic limit cycle. Global flat \texttt{presence\_penalty} $> 0$ breaks this cycle only at the cost of corrupting repeated digits, indentation, and code syntax (where valid token logit margins are $0.3$--$1.4$ logits), whereas norm-preserving geodesic column surgery (\texttt{SGNE}) lowers the cycle-exit barrier structurally without penalizing valid token reuse.
\end{enumerate}

\section*{Reproducibility, Patent Notice, and Licensing}

The Julia/Metal, Python/MLX Metal, and CUDA/Triton engines, non-dyadic Hadamard library, \texttt{.sph} packer, and JSON benchmark reports are archived in the companion \texttt{Cuckoo-v2} repository. The non-dyadic Paley-II spherical codec (\texttt{.sph}), 4-bit \texttt{RoPE-Split TieredKV}, norm-preserving geodesic weight surgery (\texttt{SGNE}), hyperbolic $\mathrm{CAT}(0)$ block indexing, and zero-rollback speculative MTP execution are the subject of Russian Patent Applications \textbf{No.\ 2026137954} and \textbf{No.\ 2026137952} (filed December 4, 2026) and \textbf{No.\ 2026138012}, \textbf{No.\ 2026138010}, and \textbf{No.\ 2026138007} (filed December 6, 2026). This manuscript text is distributed under CC BY 4.0 (no patent license under \S~2(b)(3)); all companion code, kernels, container specifications, and compressed weights are licensed under the \textbf{Cuckoo Non-Commercial Research License v1.0}: \emph{No patent license is granted for commercial use.}

\end{document}